\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=25mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact entropy intervals for quantum states under a misaligned support filter},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Exact entropy intervals for quantum states under a misaligned support filter}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A calibrated support filter can retain enough information to certify entropy without recovering the full quantum state. We derive the exact interval of von Neumann entropies compatible with any positive compressed block and its leakage mass. The endpoints are attained by a rank-preserving Gram construction and a block-diagonal state, respectively. For a uniform-rank reference whose true support may deviate from the filter by an operator-norm angle error $\eta$, the worst compatible entropy deficit has an exact quartic calibration coefficient, while the maximal gain is of order $\eta^2\log(1/\eta^2)$. With absolute probability tolerance $\delta$, the sharp joint orders are $(\delta+\eta^2)^2$ and $(\delta+\eta^2)\log(1/(\delta+\eta^2))$. Competitors are arbitrary mixed states; every joint outcome of the nominal filter is retained.
\end{abstract}

\section{Observation contract}
Let $P$ be a known calibrated orthogonal projection of rank $r$ in a finite real or complex Hilbert space of dimension $d=r+m$, $r\ge2$, $m\ge1$, and $Q=I-P$. The reference is $\rho_*=\Pi/r$ for an unknown rank-$r$ orthogonal projection $\Pi$ with $\|\Pi-P\|_{\rm op}\le\eta<1$. An actual measurement uses the nominal $P$, not $\Pi$. The fixed supported effects $E_i$ lie in $[0,P]$ and span the Hermitian matrices on $PH$ (real symmetric for the real model). For example, a family of binary effects on $PH$ gives genuine joint measurements $\{E_i,P-E_i,Q\}$; all outcomes are retained. At exact data these determine the compressed block $A=P\sigma P$ and leakage $q=\Tr Q\sigma$ of an arbitrary competing density $\sigma\ge0$, $\Tr\sigma=1$. With deterministic absolute tolerance $\delta$, compatibility means
\[
 |\Tr E(\sigma-\Pi/r)|\le\delta
\]
for each stated effect including the complementary outcomes and leakage. There is no conditional postselection or unknown measurement-channel map.

We use natural logarithms, $S(X)=-\Tr X\log X$ for positive (possibly subnormalized) $X$, and $H$ for Shannon entropy of a probability vector, with $0\log0=0$. Write
\[
 D(\delta,\eta)=\sup(\log r-S(\sigma)),\qquad
 G(\delta,\eta)=\sup(S(\sigma)-\log r),
\]
over all legal references and compatible competitors. This is certification against unrestricted competitors, not estimation of entropy \emph{within} the uniform-rank family, where the entropy is already known. A common noisy report with tolerance $\delta$ for both worlds merely replaces $\delta$ by $2\delta$ in the upper bound; the lower families below still apply.

General bounded-rank strict completeness concerns distinguishing low-rank states from arbitrary physical states \cite{bdk}, whereas here the measurement retains only a block. General entropy-continuity inequalities in trace norm \cite{aud} do not resolve the asymmetry of this particular exact observation fibre. We determine that fibre's entropy endpoints and their sharp calibration and noise behavior using standard spectral interlacing, principal angles, and entropy concavity.

\section{The entropy interval for a compressed block}
\begin{theorem}\label{interval}
Suppose $A>0$ on $PH$ has eigenvalues $a_1\ge\cdots\ge a_r>0$, and $q=1-\Tr A\ge0$. Among all density matrices with compression $A$, the entropy ranges over the entire closed interval with endpoints
\begin{align}
 S_{\min}(A)&=H(a_1+q,a_2,\ldots,a_r),\
 S_{\max}(A)&=-\sum_{i=1}^r a_i\log a_i-q\log(q/m).
\end{align}
The minimum is attained by a rank-$r$ density, the maximum by a block-diagonal density.
\end{theorem}
\begin{proof}
Let $\lambda_1\ge\cdots\ge\lambda_d$ be the eigenvalues of any compatible density. Min--max for the compression gives $\lambda_i\ge a_i$ for $i\le r$: unrestricted trial subspaces include those in $PH$. Hence for $j<r$,
\[
 \sum_{i=1}^j\lambda_i\le1-\sum_{i=j+1}^r a_i.
\]
For $j\ge r$ the sum is at most one. The sorted vector $(a_1+q,a_2,\ldots,a_r,0,\ldots,0)$ has exactly these upper prefix sums, hence majorizes the full spectrum. Schur concavity gives the stated minimum bound, without a rank restriction on $\sigma$. For orthonormal eigenvectors $e_i$ of $A$ and a unit $v\in QH$, the actual density
\[
 |\sqrt{a_1}e_1+\sqrt qv\rangle
 \langle\sqrt{a_1}e_1+\sqrt qv|+
 \sum_{i=2}^r a_i|e_i\rangle\langle e_i|
\]
has trace one, compression $A$ and exactly the required spectrum. Its cross block is a genuine PSD Gram lift, not an independently prescribed tangent perturbation.

Pinching $P\sigma P+Q\sigma Q$ is the equal mixture of $\sigma$ and $(P-Q)\sigma(P-Q)^*$; concavity and invariance of entropy give
\[
 S(\sigma)\le S(A)+S(Q\sigma Q)\le S(A)-q\log(q/m).
\]
The last inequality is concavity at fixed trace $q$, and $A\oplus qI_Q/m$ attains it. The fibre is convex; the entropy is continuous along the segment joining its two endpoint states, so every intermediate value occurs.
\end{proof}

\section{Exact calibration uncertainty}
\begin{theorem}\label{cal}
Let $u=\eta^2$, $k=\min(r,m)$ and $k'=\min(r-1,m)$. For $0\le\eta<1$,
\[
 D(0,\eta)=\frac{(1+k'u)\log(1+k'u)+k'(1-u)\log(1-u)}{r}.
\]
For $u\le1/2$,
\[
 G(0,\eta)=-\frac{k}{r}(1-u)\log(1-u)-\frac{ku}{r}\log(ku/m).
\]
In particular
\[
 D(0,\eta)=\frac{k'(k'+1)}{2r}\eta^4+O_{d,r}(\eta^6),\qquad
 G(0,\eta)=\frac{k}{r}\eta^2\log(1/\eta^2)+O_{d,r}(\eta^2).
\]
\end{theorem}
\begin{proof}
Let the eigenvalues of $P\Pi P$ on $PH$ be $1-s_i$ in decreasing order. The squared singular values of the projection $\Pi H\to PH$ are precisely those eigenvalues, and those of its complementary map to $QH$ are $s_i$. For any unit $x\in\Pi H$, $\|Qx\|=\|(\Pi-P)x\|\le\eta$. Hence $0\le s_1\le\cdots\le s_r\le u$ and at most $k$ entries are positive by the rank bound of the complementary map. All such lists are attained: choose orthonormal $e_i\in PH$ and distinct orthonormal $v_i\in QH$ for positive $s_i$, and span $\Pi H$ by $\sqrt{1-s_i}e_i+\sqrt{s_i}v_i$ for these indices, leaving the others unchanged. On the corresponding plane, $\Pi-P$ has eigenvalues $\pm\sqrt{s_i}$ (trace zero and determinant $-s_i$). Thus the prescribed norm is exactly $\max_i\sqrt{s_i}$. This enforces the true projector constraint, not arbitrary independent block eigenvalues.

At exact data $a_i=(1-s_i)/r>0$ and $q=\sum_i s_i/r$. The minimum in Theorem~\ref{interval} has largest eigenvalue $(1+v)/r$, $v=\sum_{i=2}^r s_i$, and remaining nonzero eigenvalues $(1-s_i)/r$, $i\ge2$. In particular the smallest angle cancels. The deficit times $r$ is
\[
 (1+v)\log(1+v)+\sum_{i=2}^r(1-s_i)\log(1-s_i).
\]
Its derivative in any $s_i$ for $i\ge2$ is $\log[(1+v)/(1-s_i)]\ge0$. There are at most $k'$ positive entries among them. The maximum follows by increasing $k'$ entries to $u$, keeping the others zero; it is feasible with $s_1=0$ by the explicit rotations. Combining these rotations with the rank-$r$ minimum in Theorem~\ref{interval} gives a true same-record extremizer. Expansion of $(1+x)\log(1+x)$ gives the quartic term.

For the maximum entropy expression put $w=\sum_i s_i$. Its gain times $r$ is
\[
 -\sum_i(1-s_i)\log(1-s_i)-w\log(w/m).
\]
For $w>0$ the derivative in $s_i$ is $\log[m(1-s_i)/w]$. When $u\le1/2$, $w\le ku\le mu$ and $1-s_i\ge1-u\ge u$, so it is nonnegative. Continuity at zero and monotonicity show the maximum uses exactly $k$ entries equal to $u$, and is attained by rotations and the block-diagonal maximum. Substitution gives the stated formula and expansion. The configurations maximizing the two signs can differ.
\end{proof}

In the smallest nontrivial case $r=2,m=1$, tilt only $e_2$ through angle with sine $\eta$. The reference remains uniform rank two, whereas the exact same compressed records admit the rank-two spectrum $((1+u)/2,(1-u)/2)$; its entropy deficit is $u^2/2+O(u^3)$. The block-diagonal competitor has an additional small eigenvalue $u/2$. Thus even exact joint records can hide two qualitatively different entropy changes solely from misalignment of the filter and reference support.

\section{Joint absolute noise and calibration}
\begin{theorem}\label{noise}
Uniformly as $s=\delta+\eta^2\downarrow0$ with $s>0$ in fixed dimension and fixed informationally complete supported menu,
\[
 D(\delta,\eta)\asymp s^2,\qquad
 G(\delta,\eta)\asymp s\log(1/s).
\]
The constants may depend on the dimension and fixed menu; no assumption on the rank of the competing density is needed.
\end{theorem}
\begin{proof}
Let $A=P\sigma P$ and $A_*=P\Pi P/r$. The fixed informationally complete supported linear analysis map has a bounded inverse on its range: compactness of the unit sphere and injectivity give $\|A-A_*\|_{\rm op}\le C_L\delta$. If the supported traceless span is used instead, normalization and the leakage supply the trace, giving the same estimate. The true principal-angle restriction then implies
\[
 \|A-I_P/r\|_{\rm op}\le\eta^2/r+C_L\delta,\qquad
 q=\Tr Q\sigma\le k\eta^2/r+\delta.
\]
In particular $A>0$ near the joint origin. Its exact minimum-entropy majorizing vector from Theorem~\ref{interval} has $r$ entries with maximum deviation $O(s)$ from $1/r$ and total one. Taylor expansion of $-x\log x$ about $1/r$ cancels the sum of the linear terms; the quadratic remainder is bounded on a fixed positive neighborhood. Thus $\log r-S(\sigma)\le C s^2$, uniformly for all mixed competitors. Pinching and maximization at fixed block traces also give
\[
 S(\sigma)-\log r\le h_2(q)+q\log(m/r)\le C' s\log(1/s),
\]
where $h_2(q)=-q\log q-(1-q)\log(1-q)$.

For the $\delta$ lower choose the reference $\Pi=P$ (allowed for every $\eta$). For two orthogonal unit vectors in $PH$, the density $P/r+\delta(|e_1\rangle\langle e_1|-|e_2\rangle\langle e_2|)$ is positive for small $\delta$, has trace one, no leakage, and difference in every effect in $[0,I]$ at most $\delta$. Its loss is $r\delta^2+O_r(\delta^4)$. For gain choose $(1-\delta)P/r+\delta I_Q/m$: every probability discrepancy is at most $\delta$, and the gain is $h_2(\delta)+\delta\log(m/r)\sim\delta\log(1/\delta)$. The exact angle extremizers of Theorem~\ref{cal} also remain compatible for every nonnegative $\delta$. Taking the larger of the $\delta$ and $\eta^2$ lower bounds proves both joint orders, including paths along either axis. For a common noisy report both states may share the reference report itself in the lower construction, while the triangle inequality at worst doubles $\delta$ in the upper.
\end{proof}

The exact interval and the sharp joint laws concern the stated nominal calibrated filter, fixed finite dimension, and arbitrary density competitors. They distinguish entropy certification from full-state reconstruction: even a very small angular uncertainty can create an exact nontrivial fibre, while its one-sided entropy loss is much smaller than its entropy gain. No positive-noise exact prefactor for arbitrary fixed menus, unknown apparatus-channel correction, stochastic shot count, or dimension-uniform claim is inferred.

\paragraph{Reproducibility and disclosure.}
The accompanying exact rational and symbolic diagnostics check projector rotations, Gram states, compression, majorizing prefix identities and the quartic coefficient. These supplement the analytic proof. This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research, checking, and manuscript preparation.

\end{document}